\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={An explicit autonomy gap for a noisy quantum countershift},pdfauthor={Mark Gladden},pdfsubject={C139 / D53-0096a}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\ran}{ran}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\eps}{\varepsilon}
\newcommand{\Lclass}{\mathfrak L_1(M)}
\title{An explicit autonomy gap\\for a noisy quantum countershift}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A local driven evolution can produce an entanglement-breaking channel that every static local generator misses by a positive amount. We make this separation explicit for two counterpropagating qubits per cell followed by onsite depolarization. On a five-cell ring, we bound the endpoint error of every nearest-neighbor Gorini--Kossakowski--Sudarshan--Lindblad generator with bounded integrated local strength, allowing interactions, spatial inhomogeneity, and nonunitality. A driven realization has strength below 16; at that budget the proved induced Hilbert--Schmidt channel-distance lower bound is $8.51\times10^{-8}$. Endpoint commutation controls nonunital growth and leakage from an isolated decay band. This reduces the full many-body problem to a range-one block-circulant matrix, whose logarithm branches are excluded quantitatively by a cyclotomic field norm. The result also gives a finite product-preparation/Pauli-readout certificate, with margin $8.11\times10^{-14}$, although its precision and suite size are not experimentally practical. An exact prime-ring support theorem explains the arithmetic mechanism. A separate infinite-chain argument yields a qualitative disorder-stable finite-window gap on sufficiently large rings. The results concern autonomous realizations on the specified system and within the stated local resource class.
\end{abstract}
\vspace{0.5em}]

\section{Introduction}\label{sec:introduction}
Can the external timing of a local quantum evolution be removed while keeping the same system, interaction range, and strength budget? We study this question for an entanglement-breaking spin channel with an elementary driven realization. By an \emph{autonomy gap} we mean a positive distance from its endpoint to the stated class of time-independent local generators. The driven evolution is generated at every stage by a GKSL generator and is CP divisible. The exclusion of a static local realization therefore does not diagnose environmental memory. Nor do we establish that spatial locality is the only obstruction: the existence of an unrestricted-range static Lindblad logarithm remains open for this channel.

The distinction between local implementability and autonomous local implementability is established in unitary and open-system settings. Causal unitary dynamics can have no local time-independent Hamiltonian logarithm~\cite{Zimboras}, and a driven open system can lack a time-independent Floquet Lindbladian even without a locality constraint~\cite{Schnell}. Snapshot embedding requires control of logarithm branches~\cite{Wolf}; spectral-unwinding methods can use micromotion to guide that search~\cite{Dinc}. Here the endpoint is fixed and all generators in a local, bounded-strength class are excluded analytically.

The transport and spectral mechanisms also have direct precedents. Staged helical Floquet drives realize opposite shifts~\cite{Budich}. H\"ockendorf, Alvermann, and Fehske show how opposite windings can cancel in the total spectrum yet remain nontrivial in bands separated by an imaginary-quasienergy gap~\cite[Sec.~II.D]{Hockendorf}. Koch, Hu, and Budich include quantum jumps in a dissipative helical model, analyzed in a single-particle sector~\cite[Secs.~II and V]{Koch}. At the scalar trace level, our exact prime-ring obstruction is the prime circulant denseness mechanism of Connelly et al.~\cite[Theorem~5 and Lemma~4]{Connelly}; Section~\ref{sec:exact} gives the direct reduction and a self-contained proof.

The main contribution is the controlled passage from the full interacting spin generator to this spectral and arithmetic obstruction. A candidate need not preserve a one-body sector, be unital, or respect translation symmetry. Endpoint closeness nevertheless controls its unitality defect and leakage from a fifteen-dimensional slow band. Local compression and cyclic averaging then give a necessary range-one block matrix, with a quantified error. Determinants and a cyclotomic field norm exclude every logarithm branch of that matrix, including freedoms within degenerate blocks. This yields the explicit ten-qubit separation in Theorem~\ref{thm:main}.

The article distinguishes three results. The exact prime-ring theorem has no strength bound. The five-cell approximation theorem has an explicit strength-dependent margin on the whole periodic device. The large-ring extension has a fixed finite observation window and permits disorder, but its window and tolerance are existential. Section~\ref{sec:model} states the central finite result; Sections~\ref{sec:exact}--\ref{sec:measurements} prove it and its measurement consequences. Section~\ref{sec:disorder} states the separate large-ring theorem, with its full proof in Appendix~\ref{app:qualitative}. The finite proof is independent of that appendix.

\section{Channel, resources, and main result}\label{sec:model}
\subsection{A strongly noisy countershift}
Each cell $j\in\Z_N$ contains qubits $A_j$ and $B_j$. Let $V$ move the $A$ factors one cell right and the $B$ factors one cell left. A local implementation is
\begin{equation}\label{eq:swaps}
\begin{aligned}
V={}&\left(\prod_j\mathrm{SWAP}(B_j,A_{j+1})\right)\\
&\quad\cdot\left(\prod_j\mathrm{SWAP}(A_j,B_j)\right).
\end{aligned}
\end{equation}
The tensor-factor supports of gates within each layer are disjoint. Define
\begin{equation}\label{eq:channel}
\begin{aligned}
D_q(X)&=qX+(1-q)\tr(X)I/2,\\
D_N&=\bigotimes_{j\in\Z_N}(D_a^{A_j}\otimes D_b^{B_j}),\\
E_{0,N}&=D_N\Ad_V,\qquad a=\tfrac14,\quad b=\tfrac18,
\end{aligned}
\end{equation}
where $\Ad_V(X)=VXV^\dagger$. We use the Schr\"odinger convention for finite-system channels and generators. The noise commutes with the countershift.

The channel is bistochastic and entanglement breaking. For completeness, uniformly measuring and re-preparing a pure Bloch-sphere state gives $D_{1/3}$; mixing this map with complete depolarization gives $D_q$ for $0\le q\le1/3$. Tensor products and unitary precomposition preserve entanglement breaking~\cite{Horodecki}. Thus the property holds across the whole device and any external reference, not merely between cells.

In the orthonormal Pauli basis, $E_{0,N}$ permutes strings and multiplies a string by $a^{n_A}b^{n_B}$, where $n_A,n_B$ count its nonidentity factors. It is normal in the normalized Hilbert--Schmidt inner product. Its traceless restriction has norm $a$, and its unique stationary state is $I/2^{2N}$. The isolated modulus-$a$ subspace is
\begin{equation}\label{eq:band}
\mathcal V_A=\operatorname{span}\{X_{A_j},Y_{A_j},Z_{A_j}:j\in\Z_N\}.
\end{equation}
On this subspace the channel is $aS_N\otimes I_3$, with $S_N|j\rangle=|j+1\rangle$. Every other traceless spectral modulus is at most $b$; strings of weight at least two have modulus at most $a^2$. Figure~\ref{fig:channel} shows the finite-ring construction and spectrum.

The choices obey $a^2<b<a<1/3$: both noise channels are entanglement breaking, and the slow $A$ band is separated from the $B$ band and all higher-weight modes. The later choice $N=5$ is the smallest prime exceeding the three Pauli flavors; range one then omits displacements required by the prime-ring trace argument. These choices expose the mechanism. The argument does not classify equal-noise channels or the exceptional size $N=3$.

\begin{figure*}[tb]
\centering
\includegraphics[width=0.92\textwidth]{countershift_spectrum.pdf}
\par\vspace{0.5em}\includegraphics[width=0.97\textwidth]{implementation_strip.pdf}
\caption{The five-cell noisy countershift. (a) The $A$ and $B$ tensor factors move in opposite directions around the same ring, followed by independent depolarization with factors $a=1/4$ and $b=1/8$. Each shaded radial pair is one cell. The arrows depict the endpoint permutation; Eq.~\eqref{eq:swaps} implements it in two local SWAP layers. (b) On the traceless space, the five $A$-band eigenvalues $a e^{2\pi i j/5}$ and the five $B$-band eigenvalues $b e^{-2\pi i j/5}$ each have Pauli-flavor multiplicity three. All higher-weight eigenvalues lie in the shaded disk of radius $a^2$. The identity eigenvalue $1$ is omitted. Dashed circles are guides, not continuous finite-ring spectra. (c) The implementation stages in temporal order, with their integrated per-cell induced-$2$-norm bounds; their sum is $3\pi+\log32$.}\label{fig:channel}
\end{figure*}

\subsection{Local autonomous competitors}
Write $\tau(X)=\tr(X)/d$ and $\norm{X}_2^2=\tau(X^\dagger X)$, with $d=2^{2N}$. For a superoperator, $\norm{\cdot}_{2\to2}$ is the induced norm, not the Frobenius norm of its transfer matrix. Normalizing the trace does not change an induced norm on a fixed matrix algebra.

Absorb the endpoint time $T$ into the Schr\"odinger generator $L$. On the five-cell ring, define $\Lclass$ to be the set of generators admitting a decomposition
\begin{equation}\label{eq:resource}
\begin{gathered}
L=\sum_XL_X,\qquad \diam_{\Z_5}(X)\le1,\\
J_2(\{L_X\}):=\max_j\sum_{X\ni j}\norm{L_X}_{2\to2}\le M.
\end{gathered}
\end{equation}
Each $L_X$ is a supported GKSL generator~\cite{GKS,Lindblad}, extended by the identity superoperator outside $X$. Thus a term acts on one cell or two adjacent cells, and arbitrary four-qubit interactions on an edge are allowed. The theorem requires the existence of a decomposition satisfying~\eqref{eq:resource}; it does not optimize a preferred representation of the generator. Before absorbing time, the bound is $TJ_2(\{L_X\})\le M$. We abbreviate this as $J_2(L)$ when the chosen decomposition is understood.

No translation symmetry, global or termwise unitality, Gaussian structure, weak-interaction assumption, or closed few-body sector is imposed. The system consists of these ten qubits; persistent ancillary controllers are outside this class. Define a finite-data distance by
\begin{equation}\label{eq:test}
\begin{aligned}
\mathcal S_1&=\{(I\pm X)/2,(I\pm Y)/2,(I\pm Z)/2\},\\
d_{\rm test}(F,E)&=\max_{\substack{\rho\in\mathcal S_1^{\otimes10}\\P\in\mathcal P_{10}}}
 \abs{\tr[P(F-E)(\rho)]},
\end{aligned}
\end{equation}
where $\mathcal P_{10}=\{I,X,Y,Z\}^{\otimes10}$. Each entry is an expectation obtained from a product preparation and local Pauli readout.

\begin{theorem}[Explicit finite-system separation]\label{thm:main}
For $N=5$ and $M\ge1$, every $L\in\Lclass$ obeys
\begin{equation}\label{eq:kappa}
\begin{aligned}
\norm{e^L-E_{0,5}}_{2\to2}&\ge\kappa(M),\\
\kappa(M)&:=\frac{2}{225(M+1)(1+384M)},\\
d_{\rm test}(e^L,E_{0,5})&\ge g(M):=\frac{\kappa(M)}{16^5}.
\end{aligned}
\end{equation}
There is a nearest-neighbor time-dependent GKSL realization of $E_{0,5}$ whose integrated local strength is at most $3\pi+\log32<16$.
\end{theorem}

At the budget $M=16$ allowed for that driven realization,
\begin{equation}\label{eq:values}
\begin{aligned}
\kappa(16)&=\frac{2}{23\,504\,625}\simeq8.50896\times10^{-8},\\
g(16)&=\frac{1}{12\,323\,192\,832\,000}\simeq8.11478\times10^{-14}.
\end{aligned}
\end{equation}

These are lower bounds on the optimal errors. The two norms measure different things, and the measurement conversion loses the factor $16^5=1\,048\,576$. The fixed suite has at most $24^{10}=63\,403\,380\,965\,376$ preparation/readout pairs. Every allowed generator fails at least one member, which may depend on the generator. These numbers describe a finite mathematical certificate, with no claim of efficient setting selection or practical precision.

\subsection{The driven resource comparison}
A SWAP gate can be generated, up to an irrelevant phase, by the integrated Hamiltonian $(\pi/2)\mathrm{SWAP}$. Its commutator superoperator has induced $2$-norm at most $\pi$. The first layer of~\eqref{eq:swaps} contributes at most $\pi$ per cell, and the second at most $2\pi$, since two edge terms meet each cell. Onsite generators $-\log q\,(D_0-\id)$ supply the two depolarizing factors, with total contribution $-\log a-\log b=\log32$. Hence
\begin{equation}\label{eq:driven}
\int J_2(L(t))\,dt\le3\pi+\log32\simeq12.8905.
\end{equation}
Changing the durations of the stages leaves this integrated bound unchanged. The comparison therefore permits the explicit driven implementation within the same strength budget.

\section{Exact support forced by a decay band}\label{sec:exact}
The exact obstruction isolates the spectral and arithmetic parts of the argument before endpoint errors are introduced.

\begin{theorem}[Prime-ring support]\label{thm:prime}
Let $N>3$ be prime and $T>0$. If any complex linear superoperator $L$ on the full $2N$-qubit matrix algebra satisfies $e^{TL}=E_{0,N}$, then its restriction to $\mathcal V_A$ has a nonzero block at every nonzero cell displacement. Consequently, a decomposition of $L$ into supported linear maps of cyclic support diameter at most $R$ must have $R\ge(N-1)/2$.
\end{theorem}

\begin{proof}
Every matrix commutes with its exponential. Since $E_{0,N}$ is normal and its modulus-$a$ spectral subspace is exactly~\eqref{eq:band}, $L$ preserves that subspace. Set $K=L|_{\mathcal V_A}$. It commutes with $S_N\otimes I_3$, so
\begin{equation}\label{eq:circulant}
K=\sum_{r=0}^{N-1}S_N^r\otimes K_r.
\end{equation}
Choose the Fourier convention in which the shift has eigenvalues $\zeta^j$, $\zeta=e^{2\pi i/N}$. The $3\times3$ blocks satisfy $e^{TK(j)}=a\zeta^jI_3$. Taking determinants gives
\begin{equation}\label{eq:exacttrace}
T\tr K(j)=3\log a+2\pi i x_j,\qquad x_j=3j/N+n_j,
\end{equation}
with arbitrary integers $n_j$. No diagonalization of $K(j)$ or branch choice is required.

If $\tr K_r=0$ at any $r\ne0$, Fourier inversion gives $\sum_jx_j\zeta^{-rj}=0$. The rational polynomial $\sum_jx_jz^j$ has degree at most $N-1$, whereas the minimal polynomial of $\zeta^{-r}$ is $1+z+\cdots+z^{N-1}$. All $x_j$ would therefore be equal. This contradicts $x_1-x_0=3/N+n_1-n_0\ne0$. Thus every $K_r$, $r\ne0$, is nonzero. This is the prime cyclotomic denseness argument of Ref.~\cite{Connelly}, applied to the block traces.

A supported linear term can connect a Pauli confined to $A_j$ with a Pauli confined to $A_k$, $j\ne k$, only if its support contains both cells. If it omits the input cell, that traceless input factor remains outside its action; if it omits the output cell, it cannot create the required factor there. Support diameter $R$ therefore forces $K_r=0$ at separations exceeding $R$, proving the claim.
\end{proof}

The connection to Ref.~\cite{Connelly} is direct. Define the scalar circulant $H$ with real Fourier eigenvalues
\[
 h_j=-i\{T\tr K(j)-3\log a\}=2\pi(3j/N+n_j).
\]
Then $H$ is Hermitian and $e^{iH}=S_N^3$. Since $\gcd(3,N)=1$, powers of this shift give universal perfect state transfer. Connelly et al.'s prime denseness lemma therefore forces every nonzero-displacement coefficient of $H$, equivalently every such trace coefficient of $K$, to be nonzero. The reduction from the full channel to these traces is what makes that scalar obstruction applicable here.

The conclusion concerns every complex linear logarithm and is independent of its strength. It does not establish that a spatially unrestricted Lindblad logarithm exists. The same proof applies to an isolated band $qS_N\otimes I_m$ when $N$ is prime and $N\nmid m$.

In the translation-invariant one-body symbol,
\begin{equation}\label{eq:windings}
\begin{aligned}
E_1(k)&=\operatorname{diag}(ae^{ik}I_3,be^{-ik}I_3),\\
\det E_1(k)&=(ab)^3.
\end{aligned}
\end{equation}
The total determinant has zero winding, while the separated $A$ and $B$ bands contribute $+3$ and $-3$. This is the separated-band distinction of Ref.~\cite{Hockendorf}. The unitary countershift has trivial total QCA index: the right- and left-moving qubit contributions cancel in the logarithmic convention~\cite{GNVW}. This is consistent with its two-layer circuit. More generally, zero index permits a time-dependent local Hamiltonian realization under appropriate locality assumptions; it does not supply a static one~\cite[Corollary~5.16 and following discussion]{Ranard}. No unitary QCA index is assigned to the noisy channel. Information currents for nonunitary QCA are a different, generally nonrigid construction~\cite{Wagner}. Here noise isolates a transport band, and endpoint commutation forces an autonomous logarithm to respect that band.

\section{Approximate reduction of an interacting generator}\label{sec:reduction}
For a fixed ring and fixed budget, compactness of the supported-GKSL parameter set already turns Theorem~\ref{thm:prime}'s exact exclusion into some positive distance. The purpose of the following estimates is to make that distance explicit. Table~\ref{tab:proof} records the dependencies: complete positivity controls transient growth, locality constrains the compressed matrix, and arithmetic excludes its endpoint. The compressed matrices are auxiliary operators and need not be GKSL generators.

\begin{table*}[t]
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\textwidth}{@{}p{0.20\textwidth}p{0.32\textwidth}X@{}}
\toprule
Step & Input used & Necessary consequence \\
\midrule
Endpoint commutation & $[L,e^L]=0$ and $\|L\|\le5M$ & $\|[L,E_0]\|\le10M\eta$; the identity defect is small. \\
Transient growth & GKSL energy identity and the target's traceless contraction & If $\eta\le3/(640M)$, then $\|e^{tL}\|\le e^t$, also for the relevant compressions and averages. \\
Local band reduction & Supported GKSL terms, spectral gap $a-b=1/8$, and Duhamel's formula & $K=PLP$ has range one and $\|K\|\le M$; leakage controls the error of $e^K$. \\
Cyclic average & Approximate commutation with $S_5\otimes I_3$ & A range-one circulant $\overline K$ satisfies $\|e^{\overline K}-aS\|\le(1+384M)\eta$. \\
All-branch obstruction & Block determinants, prime five, and a nonzero cyclotomic norm & The same error is at least $2/[225(M+1)]$ in the small-error regime. \\
\bottomrule
\end{tabularx}
\caption{Proof of the explicit finite gap. Here $\eta=\|e^L-E_0\|_{2\to2}$. The table summarizes the estimates proved in Sections~\ref{sec:reduction}--\ref{sec:arithmetic}; no invariance of the candidate's one-body sector is assumed.}\label{tab:proof}
\end{table*}

We now prove Theorem~\ref{thm:main}. Set $E_0=E_{0,5}$, $d=2^{10}=1024$, and suppress the subscript $2\to2$ on superoperator norms. Let
\begin{equation}\label{eq:error}
F=e^L,\qquad \eta=\norm{F-E_0},\qquad B=5M.
\end{equation}
From~\eqref{eq:resource}, $\norm{L}\le\sum_X\norm{L_X}\le B$. Let $P$ project orthogonally onto the fifteen-dimensional space $\mathcal V_A$, $P_{\one}$ onto the identity, and $Q=I-P_{\one}-P$. The traceless space $P+Q$ is invariant under every trace-preserving semigroup. On it,
\begin{equation}\label{eq:complement}
E_0P=aSP,\qquad E_Q=QE_0Q,\qquad \norm{E_Q}\le b,
\end{equation}
with $S=S_5\otimes I_3$. Excluding the identity is essential to the last estimate.

\subsection{Endpoint error controls nonunital growth}
Because $[L,F]=0$,
\begin{equation}\label{eq:commutator}
\norm{[L,E_0]}\le2B\eta.
\end{equation}
The operator $L(I)$ is traceless, and
$(I-E_0)L(I)=[L,E_0](I)$. Since $\norm{I}_2=1$ and $E_0$ contracts the traceless space by $a$,
\begin{equation}\label{eq:defect}
\norm{L(I)}_2\le\frac{2B\eta}{1-a}.
\end{equation}

For $G=L^\dagger$, write a finite-dimensional GKSL representation with Hermitian Hamiltonian $H$ and jumps $V_\nu$. The standard dissipation identity is
\begin{equation}\label{eq:carre}
\begin{aligned}
&G(A^\dagger A)-G(A^\dagger)A-A^\dagger G(A)\\
&\hspace{2em}=\sum_\nu[V_\nu,A]^\dagger[V_\nu,A]\succeq0.
\end{aligned}
\end{equation}
Its normalized trace gives the exact energy-defect identity
\begin{equation}\label{eq:energyidentity}
\begin{aligned}
&\tau\!\left(L(I)A^\dagger A\right)
 -2\Rea\tau\!\left(A^\dagger G(A)\right)\\
&\hspace{2em}=\sum_\nu\tau\!\left([V_\nu,A]^\dagger[V_\nu,A]\right)\ge0.
\end{aligned}
\end{equation}
The defect trace is real. This familiar relation between unitality and Hilbert--Schmidt dissipation is discussed by Lidar, Shabani, and Alicki~\cite{Lidar}; the commutator-square identity is also explicit in Ref.~\cite[after Theorem~1]{Nachtergaele}. Appendix~\ref{app:energy} supplies the conventions and a nonunital control. Equations~\eqref{eq:carre}--\eqref{eq:energyidentity} are the part checked by the supplied Lean companion.

Analytically, Hermiticity of $L(I)$ further implies
\begin{equation}\label{eq:opnormenergy}
2\Rea\langle A,GA\rangle_2
\le\norm{L(I)}_\infty\norm{A}_2^2.
\end{equation}
For a matrix $H_0$, let $\omega(H_0)=\lambda_{\max}((H_0+H_0^\dagger)/2)$ be its numerical abscissa. The adjoints $L,G$ have the same numerical abscissa, and $\norm{L(I)}_\infty\le\sqrt d\norm{L(I)}_2$. Equations~\eqref{eq:defect} and~\eqref{eq:opnormenergy} therefore yield
\begin{equation}\label{eq:abscissa}
\omega(L)\le\frac{\sqrt d\,B\eta}{1-a}.
\end{equation}
Differentiating $\norm{e^{tH_0}v}_2^2$ proves $\norm{e^{tH_0}}\le e^{t\omega(H_0)}$. In particular,
\begin{equation}\label{eq:smallness}
\eta\le\eta_0:=\frac{1-a}{\sqrt d B}=\frac{3}{640M}
\end{equation}
makes $\norm{e^{tL}}\le e^t$. The same bound holds for orthogonal compressions of $L$ and averages of their unitary conjugates. This controls transient amplification without incorrectly assuming that a nonunital semigroup is Hilbert--Schmidt contractive.

\subsection{Local compression and controlled leakage}
Let $K=PLP$ on $\mathcal V_A$. If an input $A$ Pauli lies outside $X$, it is a spectator under $L_X$. Its coefficient on the same one-body output is multiplied by $\tau_X(L_X(I_X))=0$, and every other one-body overlap vanishes. Thus $PL_XP$ acts only on the $A$ modes in $X$. If $P_X$ projects onto these modes and $g_X=\norm{L_X}$, then
\begin{equation}\label{eq:compressionnorm}
\begin{aligned}
\abs{\langle v,Kw\rangle}
&\le\sum_Xg_X\norm{P_Xv}\norm{P_Xw}\\
&\le\left(\sum_Xg_X\norm{P_Xv}^2\right)^{1/2}
     \left(\sum_Xg_X\norm{P_Xw}^2\right)^{1/2}\\
&\le M\norm{v}\norm{w}.
\end{aligned}
\end{equation}
Consequently $\norm{K}\le M$, and $K$ has only displacements $0,\pm1$. We have not assumed that $\mathcal V_A$ is invariant under $L$.

The off-diagonal commutator block satisfies
\begin{equation}\label{eq:sylvester}
C:=Q[L,E_0]P=(QLP)aS-E_Q(QLP).
\end{equation}
Iterating this Sylvester equation using $\norm{E_Q/a}\le b/a<1$ gives
\begin{equation}\label{eq:leakage}
\norm{QLP}\le\frac{\norm{C}}{a-b}\le16B\eta.
\end{equation}
Let $\iota_A:\mathcal V_A\hookrightarrow\mathcal B((\C^2)^{\otimes10})$ denote the inclusion. Trace preservation makes $L\iota_A-\iota_AK=QL\iota_A$: there is no identity component. Under~\eqref{eq:smallness}, Duhamel's formula and the common numerical-abscissa bound yield
\begin{equation}\label{eq:duhamel1}
\begin{aligned}
\norm{e^L\iota_A-\iota_Ae^K}
&\le\int_0^1\norm{e^{(1-t)L}}\norm{QLP}\norm{e^{tK}}\,dt\\
&\le16eB\eta.
\end{aligned}
\end{equation}
Hence $\norm{e^K-aS}\le(1+16eB)\eta$. The projected exponential is justified by this bound, not by a reduced-channel ansatz.

\subsection{Averaging only the necessary band matrix}
Define
\begin{equation}\label{eq:average}
\overline K=\frac15\sum_{r=0}^4S^rKS^{-r}.
\end{equation}
It is block circulant, has range one, and satisfies $\norm{\overline K}\le M$ and $\omega(\overline K)\le1$. Equation~\eqref{eq:commutator} gives $\norm{[K,S]}\le2B\eta/a$. Telescoping along the shorter direction on the five-cycle, whose mean distance is $(0+1+2+2+1)/5=6/5$, proves
\begin{equation}\label{eq:averageerror}
\norm{K-\overline K}\le\frac65\frac{2B\eta}{a}=\frac{48}{5}B\eta.
\end{equation}
Another Duhamel bound therefore gives
\begin{equation}\label{eq:banderror}
\begin{aligned}
\epsilon:=\norm{e^{\overline K}-aS}
&\le(1+128eM)\eta\\
&\le(1+384M)\eta.
\end{aligned}
\end{equation}
Neither $K$ nor $\overline K$ is asserted to be a physical Lindbladian. Averaging does not preserve an endpoint exponential; Eq.~\eqref{eq:averageerror} quantifies its cost.

\section{A quantitative obstruction to every branch}\label{sec:arithmetic}
\begin{lemma}[Five-cycle arithmetic]\label{lem:arithmetic}
Let $\overline K$ be block circulant on $\C^5\otimes\C^3$, have cyclic range one, and satisfy $\norm{\overline K}\le M$, $M\ge1$. If $\epsilon=\norm{e^{\overline K}-aS}\le a/2$, then
\begin{equation}\label{eq:arithbound}
\epsilon\ge\frac{2}{225(M+1)}.
\end{equation}
\end{lemma}
\begin{proof}
Diagonalize the spatial shift only, and let $K_j$ be the resulting $3\times3$ blocks, $0\le j<5$, with $\zeta=e^{2\pi i/5}$. Set
\begin{equation}\label{eq:uj}
\begin{aligned}
Z_j&=(a\zeta^j)^{-1}e^{K_j}-I_3,\\
u_j&=\tr\log(I_3+Z_j).
\end{aligned}
\end{equation}
The power-series logarithm is valid since $\norm{Z_j}\le\epsilon/a\le1/2$. Thus
\begin{equation}\label{eq:ubounds}
\begin{gathered}
\abs{u_j}\le3[-\log(1-\epsilon/a)]\le24\epsilon,\\
\abs{u_j}\le3\log2.
\end{gathered}
\end{equation}
Determinants, rather than an eigenbasis of $K_j$, give
\begin{equation}\label{eq:approxtrace}
\begin{gathered}
\tr K_j=3\log a+2\pi i x_j+u_j,\\
x_j=3j/5+n_j,\quad n_j\in\Z.
\end{gathered}
\end{equation}
Taking imaginary parts and using $\abs{\tr K_j}\le3M$ yields
\begin{equation}\label{eq:height}
\abs{x_j}\le\frac{3M+3\log2}{2\pi}<H:=\frac{M+1}{2}.
\end{equation}
No independent bound or selection of the integers $n_j$ has been assumed.

Define $\beta_r=5^{-1}\sum_{j=0}^4x_j\zeta^{-rj}$, $1\le r\le4$. Range one makes the $r=2,3$ Fourier coefficients of $\tr K_j$ vanish, so
\begin{equation}\label{eq:betabounds}
\begin{gathered}
\abs{\beta_2},\abs{\beta_3}\le\frac{24\epsilon}{2\pi}\le4\epsilon,\\
\abs{\beta_1},\abs{\beta_4}\le H.
\end{gathered}
\end{equation}
At any nontrivial fifth root $z$, with $n(z)=\sum_{j=0}^4n_jz^j$,
\begin{equation}\label{eq:betaformula}
\beta(z)=\frac15\left(n(z)-\frac3{1-z}\right)
         =\frac{(1-z)n(z)-3}{5(1-z)}.
\end{equation}
The numerator is an algebraic integer and is nonzero: otherwise the polynomial $\sum_jx_jz^j$ would vanish at a primitive fifth root, forcing all $x_j$ to agree, contrary to $x_1-x_0=3/5+n_1-n_0$.

The four $\beta_r$ are the Galois conjugates of $\beta(\zeta)$. A nonzero algebraic integer has nonzero integral field norm, and $\operatorname{Norm}_{\Q(\zeta)/\Q}(1-\zeta)=5$. Therefore
\begin{equation}\label{eq:normproduct}
\abs{\prod_{r=1}^4\beta_r}\ge5^{-5}.
\end{equation}
Combining~\eqref{eq:betabounds} and~\eqref{eq:normproduct}, and using $\sqrt5<9/4$, gives
\begin{equation}\label{eq:arithfinish}
\epsilon\ge\frac{1}{100\sqrt5 H}
>\frac{1}{225H}=\frac{2}{225(M+1)}.
\end{equation}
This proves the stated non-strict bound.
\end{proof}

The logarithm in~\eqref{eq:uj} is local to a matrix within distance $1/2$ of the identity. It does not choose a principal logarithm of the full endpoint. Arbitrary integers and continuous similarities inside degenerate blocks remain covered by~\eqref{eq:approxtrace}. Such degeneracies are a real issue in Lindbladian estimation~\cite{Liu}; taking a trace avoids imposing a preferred block eigenbasis.

\begin{proof}[Proof of the induced-norm bound in Theorem~\ref{thm:main}]
Suppose $\eta<\kappa(M)$. For $M\ge1$, direct comparison gives $\kappa(M)<3/(640M)$, so~\eqref{eq:smallness} holds. Equation~\eqref{eq:banderror} then implies
\begin{equation}
\epsilon<\frac{2}{225(M+1)}\le\frac1{225}<\frac18=\frac a2,
\end{equation}
contradicting Lemma~\ref{lem:arithmetic}.
\end{proof}

The strength assumption is material. The exact theorem forbids a zero coefficient, but alone gives no lower bound on its size across unbounded branches. The field norm in~\eqref{eq:normproduct} becomes a useful lower bound only after~\eqref{eq:height} controls the permitted short-range coefficients. This is not a proof of strength-independent approximation exclusion.

\section{Measurement consequence and endpoint stability}\label{sec:measurements}
\subsection{Product preparations give a finite certificate}
Let $A_{P,Q}=\tau(P(F-E_0)(Q))$ be a Pauli-transfer entry. For each input Pauli $Q$, choose its eigenbasis on nonidentity factors and the $Z$ basis on identity factors. Then $Q/d$ is a signed sum of $2^{10}$ states in $\mathcal S_1^{\otimes10}$, with coefficients of magnitude $2^{-10}$. Consequently
\begin{equation}\label{eq:entrybound}
\abs{A_{P,Q}}\le d_{\rm test}(F,E_0).
\end{equation}
The transfer matrix has dimension $d^2=16^5$. Its induced norm is at most its Frobenius norm, so
\begin{equation}\label{eq:testconversion}
\norm{F-E_0}_{2\to2}\le d^2 d_{\rm test}(F,E_0).
\end{equation}
Together with the proved induced-norm bound, this establishes the remaining claim of Theorem~\ref{thm:main}.

The detecting experiment may depend on the competitor. No single universal Pauli setting, efficient selection algorithm, or favorable sampling complexity is asserted. If a measured channel lies within $g(M)/3$ of the target in every suite expectation, every competitor differs from that channel by at least $2g(M)/3$ in some expectation. Preparation, readout, and statistical errors must all fit within that tolerance.

These endpoint tests address exclusion of an entire generator class. Fitting noisy process data to a Lindbladian is a related computational problem~\cite{Onorati,Liu}. Recent structure-learning work uses local strength bounds and product Pauli experiments at multiple short evolution times~\cite{Moebus}. Those learning guarantees do not turn the present single-endpoint certificate into an efficient protocol.

\subsection{Nonunital changes of the endpoint}
For any channel $\widetilde E$, the triangle inequality gives
\begin{equation}\label{eq:stability}
\begin{gathered}
d_{\rm test}(\widetilde E,E_0)\le r\quad\Longrightarrow\\
\inf_{L\in\Lclass}
d_{\rm test}(e^L,\widetilde E)\ge g(M)-r.
\end{gathered}
\end{equation}
For an output layer $C=\bigotimes_{j=0}^4C_j$ of arbitrary cell CPTP maps,
\begin{equation}\label{eq:outputlayer}
d_{\rm test}(CE_0,E_0)
\le\norm{C-\id}_\diamond
\le\sum_{j=0}^4\norm{C_j-\id}_\diamond.
\end{equation}
The maps need not be unital. If each cell error is at most $g(M)/10$, at least half the gap remains. At $M=16$ this sufficient per-cell tolerance is only $8.11\times10^{-15}$.

Postprocessing preserves entanglement breaking. An arbitrary CPTP output layer need not admit a driven Markovian implementation; that additional property holds, for example, for appended onsite unitary or amplitude-damping evolutions, with their extra resource cost counted separately. Likewise, nearby arbitrary channels in~\eqref{eq:stability} need not share the target's spectral band.

\subsection{Other resource norms}
If the local budget is instead $\max_j\sum_{X\ni j}\norm{L_X}_\diamond\le M_\diamond$, a one- or two-cell term has Hilbert-space dimension $d_X\le16$ and
\begin{equation}\label{eq:diamondconvert}
\norm{L_X}_{2\to2}\le\sqrt{d_X}\norm{L_X}_\diamond
\le4\norm{L_X}_\diamond.
\end{equation}
Thus Theorem~\ref{thm:main} applies with $M=4M_\diamond$ when this is at least one. A conservative diamond budget for the driven construction is $3\pi+2\log32<20$. At $M_\diamond=20$ the readout lower bound is
\begin{equation}
g(80)=\frac{1}{293\,543\,726\,284\,800}
\simeq3.40665\times10^{-15}.
\end{equation}
Norm conversion is a bound, not an identification of the two resource conventions.

\section{Disorder and fixed finite windows on large rings}\label{sec:disorder}
The next theorem concerns a fixed observation window in arbitrarily large rings. Unlike Theorem~\ref{thm:main}, it allows any fixed interaction range and bounded local diamond strength, and does not compute its window, tolerance, or size threshold. We use Heisenberg generators $G$ in this section and Appendix~\ref{app:qualitative}, because the infinite system is described on its quasi-local observable algebra; their Schr\"odinger duals are $G^\dagger$. Let
\begin{equation}\label{eq:disordered}
\begin{gathered}
E_{C,N}=\left(\bigotimes_{j\in\Z_N}C_j\right)E_{0,N},\\
\norm{C_j-\id}_{2\to2}\le\delta_0<\tfrac14,
\end{gathered}
\end{equation}
where $0\le\delta_0$ and every $C_j$ is a bistochastic channel on one cell. The cell maps can be entangling, nonperiodic, and unrelated to one another. On the infinite chain write $\Phi_C=E_C^\dagger$ for the quasi-local Heisenberg channel.

For $I_\ell=[-\ell,\ell]$, prepare any product of six Pauli eigenstates on its $q_\ell=2(2\ell+1)$ qubits, with the complement maximally mixed, and read any Pauli supported in $I_\ell$. Let $d_{\ell,N}$ be the maximum expectation discrepancy over this finite suite on a ring large enough to contain the window. Unlike~\eqref{eq:test}, it observes only a fixed part of a potentially much larger device.

\begin{theorem}[Qualitative uniform finite-window separation]\label{thm:window}
Fix $0\le\delta_0<1/4$, a nonnegative integer interaction diameter $R$, and $0\le M_\diamond<\infty$. There are integers $\ell\ge0$, $N_0\ge1$, and $\eps>0$ such that, for all $N\ge N_0$,
\begin{equation}\label{eq:window}
d_{\ell,N}(e^{G_N},E_{C,N}^\dagger)\ge\eps
\end{equation}
for every endpoint~\eqref{eq:disordered} and every Heisenberg generator $G_N=\sum_XG_{N,X}$ made of supported GKSL terms satisfying
\begin{equation}\label{eq:diamondclass}
\diam(X)\le R,\qquad
\sup_j\sum_{X\ni j}\norm{G_{N,X}^\dagger}_\diamond\le M_\diamond.
\end{equation}
No stationarity or translation hypothesis is imposed on the competitors. If each output cell map is changed by diamond distance at most $u$, the lower bound becomes $\eps-(2\ell+1)u$.
\end{theorem}

The constants $\ell,\eps,N_0$ depend only on $\delta_0,R,M_\diamond$. This is a uniform static-exclusion theorem for the whole channel family. It does not assert that every allowed bistochastic output map has a driven GKSL realization. For onsite unitary-conjugation maps, a range-one driven realization follows by appending an onsite Hamiltonian stage. Its extra resource cost must be included; a matched-budget comparison requires $R\ge1$ and a budget covering the total drive.

Here $d_{\ell,N}$ is applied to Heisenberg channels, using the same physical preparations and readouts as its Schr\"odinger dual. Appendix~\ref{app:qualitative} gives the full proof. Unique relaxation to the trace first forces any hypothetical embedding to preserve that state. Noise then regularizes an isolated band in operator weight; balancing local terms and constructing local band coordinates produces a bounded generator on three modes per cell. Only at that stage is the half-chain index used. The spectral construction starts from the size-independent perturbation bound
\begin{equation}\label{eq:uniformperturbation}
\norm{E_C-E_0}_{2\to2}\le\delta_0/4.
\end{equation}
Strong product noise suppresses the effect of extensive bistochastic disorder on high-weight strings. A dressed slow band remains isolated. Weight estimates and localized spectral transport then turn any hypothetical interacting generator on that band into a bounded, exponentially local operator on $\ell^2(\Z)\otimes\C^3$. A half-chain Fredholm index is nonzero for the endpoint and zero for an exponential of this restricted generator, using standard index principles~\cite{GNVW}.

An elementary coefficient bound further gives, for every local observable $O$,
\begin{equation}\label{eq:mixing}
\begin{aligned}
&\norm{\Phi_C^n(O)-\tau(O)I}_\infty\\
&\hspace{1em}\le\left(\frac{\sqrt{249}}{32}\right)^n
\norm{O-\tau(O)I}_{\mathrm P,1},
\end{aligned}
\end{equation}
where $\norm{\cdot}_{\mathrm P,1}$ is the sum of absolute Pauli coefficients. This is a specialization of the strong-noise ergodicity perspective of Richter and Werner~\cite{RichterWerner}. It proves uniqueness of the invariant state among all states of the quasi-local algebra. An embedding must preserve that state at every intermediate time, closing the apparent need to assume global unitality of the competitor in advance.

Finally, bounded local interactions form a compact parameter space, and dissipative locality makes endpoint expectations continuous~\cite{BarthelKliesch,Nachtergaele}. A finite separating family follows. This argument gives no numerical $\ell$, $\eps$, or $N_0$. The five-cell value in~\eqref{eq:values} cannot be substituted for any of them: a window in a large chain can interact with an unobserved environment, whereas the finite theorem concerns the whole periodic device.

One-cell data are indeed insufficient in a natural larger-chain setting. On the infinite chain or an even ring, the unperturbed countershift sends both species out of the prepared cell, so every same-cell reduced process with maximally mixed surroundings is completely depolarizing. A time-independent Hamiltonian that swaps disjoint pairs of entire neighboring cells reproduces all those data, with local diamond strength at most $\pi$. This foil is not a construction on the odd five-cell ring. It shows why the qualitative theorem needs a suitably chosen spatial suite; it does not prove that two-cell tests suffice universally.

\section{Scope and remaining questions}\label{sec:discussion}
The results distinguish three levels. Exact embedding on a prime ring forces every separation in a necessary slow-band logarithm, without a strength bound. Approximate embedding on five cells is excluded by explicit, strength-dependent inequalities. Disorder-stable approximation on large rings is excluded in a fixed finite window, but its window and tolerance are only existential. None of these statements classifies arbitrary noisy channels or excludes autonomous implementations with persistent ancillary memory.

The quantitative loss is substantial. It comes from conservative leakage and averaging estimates and, particularly, the conversion from a full transfer-matrix norm to a maximum over a large measurement suite. Reducing that loss while still excluding every allowed generator is the main practical unresolved problem. Failure of a local numerical optimizer would not provide such a certificate. The supplied finite computations check conventions and identities, not a global optimum.

Several other questions remain separate: whether an unrestricted-range Lindblad logarithm exists on odd rings; whether a useful strength-independent approximation obstruction can be proved using additional complete-positivity constraints; and whether an explicit window and tolerance can be obtained in the disordered large-system setting. Composite-ring trace cancellations and alternative controller or thermal-reference formulations are preserved in a short supporting note. No result about those unresolved formulations is used here.

\section{Verification, contributions, and availability}\label{sec:verification}
The theorems are proved analytically. A two-module Lean companion checks the finite GKSL algebra and exact normalized trace-energy identity used in~\eqref{eq:carre}--\eqref{eq:energyidentity}, together with an equality condition and a nonunital example. It does not certify the locality, arithmetic, endpoint margins, or infinite-chain theorem. Appendix~\ref{app:verification} gives the precise boundary. The accepted sources and saved compiler evidence were inspected; Lean was not rerun for this revision. Fresh replays of the finite diagnostics passed 40 and 55 checks, respectively. These checks cover finite identities and examples, not the universal generator class.

Mark Gladden directed the research through EQP AI's AbPh workflow, established its goals and controls, and supervised exploration, criticism, formalization, and manuscript development. OpenAI models contributed substantively to hypotheses, derivations, proof drafts, diagnostic code, literature comparison, internal review, formalization, and writing. Earlier blinded AI assessment covered only an initial part of the research. This revision includes an AI scientific assessment, not external human peer review. Mark Gladden is responsible for the manuscript and its eventual submission.

The accompanying materials contain editable source, figure code, unchanged scientific and formal inputs, diagnostic replay records, a source/version index, and an assessment explaining the revision. A public archival location has not yet been assigned. The author acknowledges the cited researchers and the contributors to Lean and mathlib; citation does not imply their participation or endorsement.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{The GKSL energy identity and its nonunital control}\label{app:energy}
For a Hermitian matrix $H$ and a finite jump family $V_\nu$, the conventions used in the main text are
\begin{align}
G(A)&=i[H,A]+\sum_\nu\left(V_\nu^\dagger A V_\nu
 -\tfrac12 V_\nu^\dagger V_\nu A-\tfrac12 A V_\nu^\dagger V_\nu\right),\\
L(B)&=-i[H,B]+\sum_\nu\left(V_\nu B V_\nu^\dagger
 -\tfrac12 V_\nu^\dagger V_\nu B-\tfrac12 B V_\nu^\dagger V_\nu\right).
\end{align}
Trace cyclicity gives $\tr(BG(A))=\tr(L(B)A)$, and adjoint preservation makes $G$ the Hilbert--Schmidt adjoint of $L$. The Hamiltonian derivation cancels from $G(A^\dagger A)-G(A^\dagger)A-A^\dagger G(A)$. Expanding a single jump gives
\begin{align}
&V^\dagger A^\dagger A V-V^\dagger A^\dagger V A-A^\dagger V^\dagger A V+A^\dagger V^\dagger V A\\
&\hspace{3em}=(VA-AV)^\dagger(VA-AV).
\end{align}
Summing proves~\eqref{eq:carre}. Also $L(I)=\sum_\nu(V_\nu V_\nu^\dagger-V_\nu^\dagger V_\nu)$. Taking the normalized trace of the identity, and using adjoint preservation to combine the two middle terms, gives~\eqref{eq:energyidentity}. Hermiticity of $L(I)$ and $A^\dagger A$ implies that $\tau(L(I)A^\dagger A)$ is real by trace cyclicity. For $d>0$, equality in the nonnegative remainder holds exactly when every $V_\nu$ commutes with $A$.

The next analytic inequality has a different verification status. For any Hermitian $B$, the operator order $B\preceq\norm{B}_\infty I$ gives
\begin{equation}
\tau(BA^\dagger A)\le\norm{B}_\infty\tau(A^\dagger A).
\end{equation}
Taking $B=L(I)$ proves~\eqref{eq:opnormenergy}. This elementary operator-order step is not among the accepted formal declarations of the supplied packet.

A two-dimensional example fixes the sign and normalization. Take
\begin{equation}
H=0,\qquad V=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
A=\begin{pmatrix}2&0\\0&1\end{pmatrix}.
\end{equation}
Then $G(A)=\operatorname{diag}(0,1)$ and $L(I)=\operatorname{diag}(1,-1)$, and
\begin{equation}
\Rea\tau(A^\dagger G(A))=\tfrac12,\qquad
\tau(L(I)A^\dagger A)=\tfrac32,\qquad
\tau([V,A]^\dagger[V,A])=\tfrac12.
\end{equation}
Thus the left energy term in~\eqref{eq:energyidentity} is twice $1/2$, namely $1$. Positive instantaneous Hilbert--Schmidt growth is compatible with complete positivity when the Schr\"odinger dynamics are nonunital. This example is an accepted algebraic control; it is not a candidate close to the noisy countershift.

\section{Disorder and finite-window separation}\label{app:qualitative}

We prove the qualitative statement of Theorem~\ref{thm:window}.  The proof
retains the full spin operator algebra until a local, finite-fiber spectral
band has been constructed.  This step is necessary: a one-body ansatz would
not exclude an interacting generator, and a cut commutator on the original
infinite-dimensional pattern fibers need not be compact.

\subsection{Setting and the invariant state}

On the infinite chain, let
\begin{equation}\label{eq:qa-setting}
 \begin{aligned}
 E_C&=\Bigl(\bigotimes_{j\in\Z}C_j\Bigr)D\Ad_V,\\
 \Phi_C=E_C^\dagger
   &=\Ad_V^\dagger D\Bigl(\bigotimes_{j\in\Z}C_j^\dagger\Bigr),\\
 \sup_j\norm{C_j-\id}_{2\to2}&\le\delta_0<\frac14.
 \end{aligned}
\end{equation}
where $0\le\delta_0$, each $C_j$ is a bistochastic channel on one
two-qubit cell, and $D$ has the same $a=1/4$, $b=1/8$ as in the main
text.  Products are first defined on local operators.  The quasi-local
algebra is their operator-norm completion, with product trace $\tau$.
The allowed Heisenberg generators are sums of supported GKSL terms,
\begin{equation}\label{eq:qa-resources}
 G=\sum_XG_X,\qquad \diam(X)\le R,
 \qquad
 \sup_j\sum_{X\ni j}\norm{G_X^\dagger}_\diamond\le M_\diamond<\infty.
\end{equation}
Here $R$ is a fixed nonnegative integer, time has been absorbed into $G$,
and no spatial covariance is imposed.  Each support has at most
$s_0=R+1$ cells.  Local norm equivalence gives
$J_2:=\sup_j\sum_{X\ni j}\norm{G_X}_{2\to2}
\le2^{s_0}M_\diamond$.

For a finite Pauli expansion $O=\sum_\alpha c_\alpha P_\alpha$, write
$\norm{O}_{\mathrm P,1}=\sum_\alpha|c_\alpha|$.
The fifteen nonidentity cell Paulis have depolarization multipliers
consisting of three copies of $a$, three of $b$, and nine of $ab$.
A column of the traceless Pauli-transfer matrix of $C_j^\dagger$ has
Euclidean norm at most one: bistochastic complete positivity implies
Hilbert--Schmidt contraction.  Cauchy--Schwarz therefore bounds its
coefficient sum after $D$ by
\begin{equation}\label{eq:qa-mixing}
 \begin{aligned}
 \chi&=\sqrt{3a^2+3b^2+9a^2b^2}=\frac{\sqrt{249}}{32}<1,\\
 \norm{\Phi_C^n(O)-\tau(O)\one}_\infty
 &\le \chi^n\norm{O-\tau(O)\one}_{\mathrm P,1}.
 \end{aligned}
\end{equation}
Indeed, a string occupying $w\ge1$ cells acquires coefficient sum at
most $\chi^w\le\chi$; the inverse countershift is a permutation of
Pauli strings.  Iteration proves the bound.  This elementary
specialization of strong-noise relaxation \cite{RichterWerner} needs
no smallness assumption on the bistochastic $C_j$.  Its observable
dependent prefactor does not imply a system-size-independent
trace-distance mixing time.

Every invariant state $\omega$ consequently agrees with $\tau$ on
local observables and, by density, on the entire quasi-local algebra.
If a strongly continuous unital CP semigroup $\mathcal T_t$ had
$\mathcal T_1=\Phi_C$, commutation with its endpoint would make
$\tau\circ\mathcal T_t$ another invariant state.  Thus
$\tau\circ\mathcal T_t=\tau$ for all $t\ge0$.  This establishes global
tracial invariance of a hypothetical embedding; it is not an additional
restriction on \eqref{eq:qa-resources}.  Schwarz's inequality then
gives a contraction implementation on tracial GNS.  Strong continuity
holds first on local observables and then by contraction and density.

\subsection{An isolated band on the full operator space}

Let $\mathcal H$ be the Hilbert completion of finite nonidentity Pauli
strings in the normalized tracial inner product.  The identity is
omitted.  Let $W$ count nonidentity \emph{qubit} factors.
Anchoring a string at its leftmost occupied cell gives
$\mathcal H=\bigoplus_{x\in\Z}\mathcal H_x$; each pattern fiber
$\mathcal H_x$ is countably infinite dimensional.

Interpolate $C_{j,s}=(1-s)\id+sC_j$, $0\le s\le1$, and denote the
Heisenberg endpoint by $\Phi_s$.  A bistochastic cell map preserves
both the identity and the traceless cell subspace.  On any fixed set
of $m$ occupied cells, telescoping gives
$\norm{\bigotimes C_{j,s}^\dagger-\id}\le sm\delta_0$, whereas
$\norm{D}\le a^m$.  Hence
\begin{equation}\label{eq:qa-perturb}
 \norm{\Phi_s-\Phi_0}\le\frac{s\delta_0}{4},\qquad
 \norm{\Phi_s}\le a,\qquad
 \norm{W\Phi_s}\le\sup_{k\ge1}ka^k=\frac14.
\end{equation}
Here $m$ counts occupied cells, while $k$ in the last supremum counts nonidentity qubit factors. Since $W$ commutes with $D$ and the countershift, and the bistochastic onsite layer contracts the Hilbert--Schmidt norm, $\norm{W\Phi_s}\le\norm{WD}\le\sup_{k\ge1}ka^k$.
The same tensor estimates, including a uniformly bounded second-order
remainder, make $s\mapsto\Phi_s$ continuously differentiable in norm.

The normal operator $\Phi_0$ acts on the single-$A$ Pauli sector as
$aS^{-1}\otimes I_3$, where $S|j\rangle=|j+1\rangle$; its remaining
spectral moduli are at most $b$.  On the two contours
$\Gamma_-:|z|=3/16$ and $\Gamma_+:|z|=5/16$, a Neumann-resolvent
estimate gives
\begin{equation}\label{eq:qa-resolvent}
 \norm{(z-\Phi_s)^{-1}}\le g^{-1},\qquad
 g=\frac{1-4\delta_0}{16}>0.
\end{equation}
Let $P_s$ be the annular Riesz projection and set
\begin{equation}\label{eq:qa-smoothing}
 \begin{gathered}
 Q_s=\frac{1}{2\pi i}\int_{\Gamma_+-\Gamma_-}
        z^{-1}(z-\Phi_s)^{-1}\,dz,\qquad
 \Phi_sQ_s=Q_s\Phi_s=P_s,\\
 \norm{Q_s}\le\frac2g,\qquad
 \norm{WP_s}\le\frac1g.
 \end{gathered}
\end{equation}
The contours in the integral are each counterclockwise before taking
their indicated difference.  In particular,
$\ran P_s\subset D(W)$.  Only the annular band is inverted; no inverse
on the entire operator space is required.  At $s=0$,
$\ran P_0=\mathcal H_A\simeq\ell^2(\Z)\otimes\C^3$.

\subsection{Balancing and the generator domain}

The following step allows local dissipators whose unital defects cancel
only in the total generator.  Put $L_X=G_X^\dagger$ and expand
\[
 L_X(I_X)=\sum_{p\ne I,\,\supp p\subset X}a_{X,p}p.
\]
For $Y=\supp p$, define $M_p(B)=p\tau_Y(B)$ on $Y$ and extend it by
the identity superoperator to $X\setminus Y$.  This extension, rather
than a full trace over $X$, is essential for cancellation across
different supports.  It has norm one and annihilates the trace.
Global tracial invariance of $G$ implies
\begin{equation}\label{eq:qa-balance}
 \sum_{X\supset\supp p}a_{X,p}=0
 \quad\hbox{for every nonempty physical Pauli pattern }p.
\end{equation}
To see this, evaluate $\tau(G(p))=0$; a term whose support does not
contain $\supp p$ has a traceless spectator factor.  At fixed range
the sum in \eqref{eq:qa-balance} is finite.

Define
\[
 \widetilde L_X=L_X-\sum_p a_{X,p}M_p,
 \qquad \widetilde G_X=\widetilde L_X^\dagger.
\]
Both maps annihilate the local identity and the local trace.
Equation~\eqref{eq:qa-balance} cancels their corrections in the total,
so $\sum_X\widetilde G_X=G$ on the local algebra.
For a local Pauli input, $M_p^\dagger$ can contribute only when
$\supp p$ lies within that input's support; thus this equality
requires no exchange of an uncontrolled infinite sum.
The corrected terms are linear maps,
\emph{not} asserted to be GKSL generators.  Cauchy--Schwarz over at
most $16^{s_0}$ Pauli coefficients gives
\begin{equation}\label{eq:qa-balanced-strength}
 \widetilde J_2:=
 \sup_j\sum_{X\ni j}\norm{\widetilde G_X}_{2\to2}
 \le(1+4^{s_0})J_2.
\end{equation}

Set $c=4^{s_0}\widetilde J_2$.  A Pauli-transfer column of a local
term has absolute sum at most $4^{s_0}$ times its norm.
Only terms meeting an occupied cell contribute.  Applying the same
argument to the adjoint yields, for the total matrix,
\begin{equation}\label{eq:qa-schur}
 \sum_\beta|G_{\beta\alpha}|\le cW_\alpha,
 \qquad
 \sum_\alpha|G_{\beta\alpha}|\le cW_\beta,
 \qquad
 \norm{GW^{-1}}\le c\sqrt{1+2s_0}.
\end{equation}
For the final inequality use the Schur test and
$W_\beta\le W_\alpha+2s_0\le(1+2s_0)W_\alpha$ whenever the matrix
entry is nonzero.  Moreover, $GW^{-1}$ has anchor bandwidth $R$.
Identity annihilation forbids creating a remote cluster out of the
vacuum; trace annihilation forbids erasing the entire nonidentity
part inside a support and exposing an arbitrarily distant next
cluster.  The leftmost occupied cell can therefore move only within
the range of one local term.

Finite Pauli sums belong to the domain of the actual GNS generator:
the usual local GKSL dynamics has its stated derivative on local
observables.  They are a core for the diagonal operator $W$.
Approximating in the $W$ graph norm and using \eqref{eq:qa-schur}
therefore gives, by closedness of $G$,
\begin{equation}\label{eq:qa-domain}
 D(W)\subset D(G).
\end{equation}
No assumption that finite Pauli sums form a core for $G$, or that
the dressed band is one-body, has been made.

\subsection{Local band coordinates and the index contradiction}

Relative to the anchor decomposition, $\Phi_s$ has bandwidth one and
each block diagonal has norm at most $a$.  For a bounded clipped
position function $f$ with Lipschitz constant one,
\[
 \norm{e^{\mu f}\Phi_s e^{-\mu f}-\Phi_s}
 \le2a(e^{|\mu|}-1).
\]
Choose $\mu>0$ so that the right side is less than $g/2$.
Conjugating the resolvent, applying a Neumann series, and removing
the clipping gives
\begin{equation}\label{eq:qa-anchor}
 \norm{[(z-\Phi_s)^{-1}]_{xy}}
 \le\frac2g e^{-\mu|x-y|}.
\end{equation}
This estimates operator blocks even though their fibers are infinite.
Contour integration localizes $P_s,Q_s$ exponentially.  The same
holds for $WP_s=(W\Phi_s)Q_s$, since $W\Phi_s$ is bounded and has
bandwidth one.

For $0<\nu<\mu$, use the Banach algebra norm
\[
 \norm{A}_\nu=\max\left\{
  \sup_x\sum_y e^{\nu|x-y|}\norm{A_{xy}},\,
  \sup_y\sum_x e^{\nu|x-y|}\norm{A_{xy}}\right\}.
\]
Products are bounded in this norm. A bandwidth-one operator $B$ obeys $\norm{B}_\nu\le3e^\nu\norm{B}$. The difference quotients and derivatives of $\Phi_s$ have this same bandwidth, so the norm differentiability proved above also holds in the weighted algebra. The resolvent identity and the uniform bound~\eqref{eq:qa-anchor} then make $P_s$ continuously differentiable there.
The Kato transport equation
\begin{equation}\label{eq:qa-kato}
 U'_s=[P'_s,P_s]U_s,
 \qquad U_0=I,
 \qquad P_sU_s=U_sP_0
\end{equation}
has bounded, exponentially localized solutions $U_s$ and $U_s^{-1}$.
They are operator-space similarities, not physical channels or
necessarily unitaries.

Under a hypothetical embedding, $\mathcal T_t$ commutes with its
endpoint and therefore with $P_1$.  Equations~\eqref{eq:qa-smoothing},
\eqref{eq:qa-schur}, and \eqref{eq:qa-domain} make its generator on
the entire invariant band bounded.  In the constructed coordinates
on $\mathcal H_A$, it is
\begin{equation}\label{eq:qa-restriction}
 K=P_0U_1^{-1}(GW^{-1})(WP_1)U_1P_0,
 \qquad
 A_1:=P_0U_1^{-1}\Phi_1U_1P_0=e^K.
\end{equation}
All factors defining $K$ are bounded and exponentially localized.
The exponential identity follows from the uniformly continuous
semigroup on this band, rather than from a formal compression.

The path $A_s=P_0U_s^{-1}\Phi_sU_sP_0$ is invertible and exponentially
localized on $\ell^2(\Z)\otimes\C^3$, with inverse
$P_0U_s^{-1}Q_sU_sP_0$.
Let $\Pi$ project onto $j\ge0$.
For an exponentially localized operator on this \emph{finite} fiber,
$[\Pi,A]$ is compact: its off-diagonal half-chain blocks are
Hilbert--Schmidt, bounded by a constant times
$\sum_{d\ge1}d e^{-2\nu d}<\infty$.
Thus $\Pi A_s\Pi$ is Fredholm with parametrix $\Pi A_s^{-1}\Pi$,
and its index is constant. We use the Fredholm convention $\operatorname{ind}_{F}T=\dim\ker T-\dim\ker T^\dagger$. The compression of $S^{-1}$ to the right half-chain is surjective with one-dimensional kernel. Thus, in the present Heisenberg convention, $A_0=aS^{-1}\otimes I_3$ has index $+3$.
By contrast, the invertible local path $e^{tK}$ starts at the identity
and has index zero throughout.
Equation~\eqref{eq:qa-restriction} is impossible.
This is the half-chain mechanism related to the walk index of Ref.~\cite{GNVW}. The preceding parametrix argument applies directly to the invertible, possibly nonunitary band maps used here; it does not apply a unitary-QCA classification theorem to the full noisy channel. The substantive reduction is from the full spin algebra to a local band with three coordinates per cell.  No momentum fibers or translation
symmetry are used.

\subsection{Compactness, finite experiments, and rings}

For completeness, define the infinite-chain tests underlying
$d_{\ell,N}$.  Let $I_\ell=[-\ell,\ell]$,
$q_\ell=2(2\ell+1)$, and prepare any product of the six single-qubit
Pauli eigenstates on $I_\ell$, with the tracial product state outside.
For each such state $\omega_{\ell,\sigma}$ and every Pauli $P$
supported in $I_\ell$, set
\begin{equation}\label{eq:qa-tests}
 d_\ell(\Psi,\Phi)=
 \max_{\sigma,P}
 \left|\omega_{\ell,\sigma}\bigl((\Psi-\Phi)(P)\bigr)\right|.
\end{equation}
There are at most $24^{q_\ell}$ expectations.
These pseudometrics are nondecreasing with $\ell$: maximally mixed
added qubits are convex mixtures of the larger-window preparations.
They separate quasi-local channels.
Indeed, vanishing of all tests for a fixed local $P$ forces the
tracial conditional expectations of $(\Psi-\Phi)(P)$ onto every
sufficiently large $I_\ell$ to vanish, because the product
preparations span its matrix algebra.
These conditional expectations converge in operator norm to the
quasi-local observable itself, first by finite-support approximation
and then by contractivity.

The arrays $(G_X)$ satisfying \eqref{eq:qa-resources} form a compact
space in the coordinatewise topology.
At fixed range there are finitely many support shapes meeting each
cell; the local GKSL cone intersected with a norm ball is closed and
compact in finite dimension, and the per-cell sum constraints are
closed.  The arrays $(C_j)$ in \eqref{eq:qa-setting} form another
compact product.
Endpoint evolution is continuous in local-observable operator norm.
For $e^G(P)$ this follows by truncating to a common large buffer,
using uniform dissipative locality to control the boundary error,
and then using finite-dimensional continuity in the remaining coefficients. The resource convention matches the locality hypotheses: $\norm{G_X}_{\infty\to\infty}\le\norm{G_X}_{\rm cb}=\norm{G_X^\dagger}_\diamond$, while fixed range in one dimension bounds support overlap and spatial shell growth uniformly. The quasi-locality estimate of Barthel--Kliesch~\cite[Theorem~2]{BarthelKliesch} and the thermodynamic-limit construction of Nachtergaele--Vershynina--Zagrebnov~\cite[Theorems~2--3]{Nachtergaele} therefore apply uniformly over this parameter class.
The finite-depth endpoint $\Phi_C$ is immediately continuous.

Consequently every $d_\ell(e^G,\Phi_C)$ is continuous on the compact
product of the two parameter spaces.
If no finite $\ell$ had a positive minimum, its closed zero sets
would be nonempty and nested.
Their intersection would give an exact embedding, contrary to the
index contradiction.
Some finite $\ell$ therefore has a minimum $2\varepsilon>0$,
uniformly over all the allowed arrays.
The detecting member of the finite suite may depend on the pair of
channels; the proof provides no single universal linear witness.

Choose a buffer large enough that changing interactions outside it
changes every tested expectation by at most $\varepsilon$.
Enlarge $N_0$ so that $N_0>4R$ and the buffer with its $R$-neighborhood fits without wrapping. A cyclic support of diameter at most $R$ then lifts to an ordinary support of diameter at most $R$: relative to one point its lifts lie in $[-R,R]$, where pairwise distances are less than $N/2$ and hence agree with cyclic distances.
Copy its interactions to the infinite chain and put zero
interactions outside; copy its $C_j$ and put identity channels
elsewhere.  All resource bounds are preserved.
Local endpoint data agree exactly once their causal neighborhood
is copied, and the autonomous evolutions differ by at most
$\varepsilon$ by the same uniform locality bound.
It follows that $d_{\ell,N}\ge\varepsilon$ for all $N\ge N_0$.
This proves Theorem~\ref{thm:window}, without a primality restriction.
The argument yields no numerical $\ell$, $\varepsilon$, or $N_0$.

Finally, replace $C_j$ by arbitrary CPTP maps $\widetilde C_j$ with
$\sup_j\norm{\widetilde C_j-C_j}_\diamond\le\kappa$.
Only the $n_\ell=2\ell+1$ output cells supporting a tested Pauli
enter the adjoint output layer.
Telescoping, using diamond norm one for channels and operator-norm
contraction of their adjoints, gives
\begin{equation}\label{eq:qa-nonunital}
 d_{\ell,N}(\widetilde\Phi,\Phi_C)\le n_\ell\kappa,
 \qquad
 d_{\ell,N}(e^G,\widetilde\Phi)
   \ge\varepsilon-n_\ell\kappa.
\end{equation}
Thus $\kappa<\varepsilon/(2n_\ell)$ retains a positive gap greater
than $\varepsilon/2$.
The perturbed endpoint need not preserve the trace state or have a
small global Hilbert--Schmidt perturbation.
This last step uses only finite data and does not extend the tracial
spectral construction to arbitrary nonunital channels.

\section{Boundary of the formal and computational evidence}\label{app:verification}
The companion has two accepted mathematical modules. They define literal finite Schr\"odinger and Heisenberg GKSL maps with opposite Hamiltonian signs, prove trace duality and adjoint preservation, and establish the positive commutator-square identity. They then derive the exact normalized trace-energy identity, the reality of its defect trace, its nonnegative remainder, and the equality condition in nonzero dimension. An exact two-dimensional nonunital example fixes the sign and normalization used in Appendix~\ref{app:energy}.

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}p{0.27\textwidth}X@{}}
\toprule
Evidence & Exact scope \\
\midrule
\texttt{C139GKSLAlgebra.lean} & Literal GKSL maps, trace duality, adjoint preservation, carr\'e-du-champ identity, positive-semidefinite remainder, and the identity defect $L(I)$. \\
\texttt{C139GKSLEnergy.lean} & Normalized trace-energy identity and first inequality, reality, equality iff jump commutation for nonzero dimension, and the nonunital control. \\
Analytic proof in this article & Operator-order estimate~\eqref{eq:opnormenergy}; endpoint-to-defect control; numerical abscissa; locality, compression, leakage, averaging, cyclotomic norm, every stated margin, and all of Appendix~\ref{app:qualitative}. \\
Finite diagnostic programs & Exact rational and sampled resultant identities, finite nonunital GKSL controls, local compression examples, mixing and Pauli-preparation conventions. \\
\bottomrule
\end{tabularx}
\end{center}
The formal boundary stops before the operator-norm estimate~\eqref{eq:opnormenergy}; its analytic proof is supplied in Appendix~\ref{app:energy}. A statement outside this boundary is not thereby missing a mathematical proof. Conversely, the two modules do not verify any autonomy theorem.

The archived acceptance contains successful compiler receipts and standard-only axiom audits. The source files, scope report, and saved evidence were inspected, but no fresh Lean compilation was performed here. Replays of the retained DRE2 and DRE3 diagnostic scripts passed all 40 and 55 named checks. They do not enumerate all logarithm branches, optimize over all generators, diagonalize a full ten-qubit Liouvillian, or certify the infinite-dimensional argument. The unchanged evidence and fresh execution records accompany the article.

\clearpage

\end{document}